\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.17in,textheight=8.94in,centering,headheight=14pt]{geometry}
\usepackage{amssymb,microtype,enumitem}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,102}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={Algebraizing formal functions along a free rational curve},
  pdfauthor={},pdfsubject={Algebraic geometry}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\PP}{\mathbf P^1}
\newcommand{\AAff}{\mathbf A}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Mor}{\operatorname{Mor}}
\newcommand{\m}{\mathfrak m}
\newcommand{\Ralg}{R_{\mathrm{\acute et}}}

\newcommand{\hx}{\widehat X_C}
\newcommand{\hO}{\widehat{\OO}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,itemsep=2pt,topsep=4pt}
\title[Formal functions along a free rational curve]{Algebraizing formal functions\\along a free rational curve}
\date{}
\begin{document}
\begin{abstract}
Let \(C\) be an embedded free rational curve over an algebraically
closed field. We prove that a finite
tuple of formal functions along \(C\) is induced by regular functions on a
common \'etale neighborhood of \(C\) if and only if its restriction to one
smooth slice transverse to the positive part of the tangent bundle belongs
to the henselization of the slice. The proof uses two evaluations of
infinitesimal deformations of \(C\). When every step of Mingmin Shen's
quotient sequence splits, we answer his algebraization question for
maximally free curves. One can choose algebraic parameters and preserve
any prescribed finite jet on a fixed neighborhood. If there is at least one
parameter, the same jet also has formal coordinate lifts that admit no
such algebraization.
\end{abstract}
\maketitle
\pagestyle{plain}

\section{The question and the criterion}

In positive characteristic, Shen constructs a sequence of quotients by
foliations associated with maximally free rational curves. When every
step is a splitting step, he identifies the ring of formal functions along
such an embedded curve with a power series ring. He chooses lifts of a
basis of global conormal sections as the images of its variables. In the
remark following Theorem~4.7 he asks whether the resulting formal map to
a formal disk comes from a morphism to affine space on an \'etale
neighborhood of the curve \cite[pp.~18--20]{Shen}. We use the numbering
of the third arXiv version throughout.

One can choose such lifts. For specified lifts the answer depends on
their entire power series. Our criterion works in any characteristic
and uses only freeness of the embedded curve.

Let \(k\) be an algebraically closed field and let \(X\) be an integral
separated \(k\)-scheme of finite type, smooth along the image \(C\) of a
closed immersion \(f\colon\PP\hookrightarrow X\). Suppose \(f\) is free,
so that
\begin{equation}\label{split}
 E=f^*T_X=A\oplus\OO^{m},\qquad
 A=\bigoplus_{j=1}^r\OO(d_j),\quad d_j>0,\qquad n=\dim X=r+m.
\end{equation}
The subbundle \(A\) is intrinsic since all maps \(A\to\OO^m\) vanish.
Fix \(a\in\PP(k)\) and put \(x=f(a)\). Choose a smooth integral
locally closed slice \(S\subset X\) through \(x\) with
\[
                 T_xX=A_a\oplus T_xS .
\]
Such a slice is obtained by cutting with \(r\) local functions whose
differentials restrict to a basis of \(A_a^\vee\). We write \(\II\) for
the ideal of \(C\), set \(C_q=V(\II^{q+1})\), and put
\[
 R=\Gamma(\hx,\OO_{\hx})=\varprojlim_q H^0(C_q,\OO_{C_q}),\qquad
 \rho_S\colon R\longrightarrow\hO_{S,x}.
\]
Here \(\rho_S\) is restriction via the completed local ring at \(x\).
Throughout, a hat on a local ring denotes completion at its maximal ideal.

An \emph{\'etale neighborhood of \(C\)} is a separated \'etale map
\(u\colon U\to X\) of finite type with a specified lift \(j\colon C\to U\)
of the inclusion. We may require \(U\times_X C=j(C)\), since a section of
a separated \'etale map is open and closed and we can remove its
complement over \(C\). Formal \'etaleness then
identifies the completions along the two curves.

Write \(\Ralg\subset R\) for the functions induced from such
neighborhoods. This is a subring, since fiber products give a common
neighborhood for any finite tuple.

\begin{thm}[Transverse criterion]\label{criterion}
For \(F_1,\ldots,F_s\in R\), the following are equivalent.
\begin{enumerate}
\item There are an \'etale neighborhood of \(C\) and a morphism
\(U\to\AAff^s\) inducing the given tuple.
\item For one slice as above, all \(\rho_S(F_i)\) lie in
\(\OO^h_{S,x}\subset\hO_{S,x}\).
\item For one such slice, all \(\rho_S(F_i)\) are algebraic over \(k(S)\).
\item At one closed point \(y\in C\), the images of the \(F_i\) in
\(\hO_{X,y}\) are algebraic over \(k(X)\).
\end{enumerate}
In \textup{(ii)}--\textup{(iv)}, one may equivalently use every slice or
every closed point, respectively. Moreover, \(\rho_S\) is injective.
\end{thm}

The passage from algebraicity over the ambient function field to an
\'etale neighborhood is classical. B\u adescu and Schneider
\cite[Theorem~2.5 and Remark~2.6]{BS} treat formal-rational functions,
using the normalization argument of Gieseker \cite[Theorem~4.3]{Gi}.
We include the regular case with a simultaneous choice of branch and a
test at one point. The issue in passing from \textup{(ii)} to
\textup{(iv)} is that \(S\) has codimension \(r\) in \(X\). Deformations
of the curve recover the missing directions.

\begin{thm}[Choice of parameters]\label{coordinates}
Suppose a basis of \(H^0(C,\II/\II^2)\) lifts to functions in \(R\)
vanishing on \(C\). Then for every slice, restriction identifies
\[
          (R,\Ralg)\ \simeq\ (\hO_{S,x},\OO^h_{S,x}).
\]
There is a single \'etale neighborhood \(U\) of \(C\) with a smooth map
\(h\colon U\to\AAff^m\) sending \(C\) to \(0\) and inducing formal
coordinates. The curve is very free in the fiber over \(0\).

For each \(q\geq 1\), every prescribed system of formal coordinates
can be matched on \(C_q\) by a polynomial in \(h\) with invertible linear
part. If \(m>0\), the same restriction to \(C_q\) also extends to a
system of formal coordinates that cannot be induced on any \'etale
neighborhood of \(C\).
\end{thm}

By a system of formal coordinates we mean an \(m\)-tuple in the
augmentation ideal inducing an isomorphism \(k[[t_1,\ldots,t_m]]\to R\).
The lifting hypothesis in Theorem~\ref{coordinates} holds in Shen's
setting, as explained in Section~\ref{shen-section}. When \(m=0\) the
formal disk is a point.

\section{From one completed local ring to a neighborhood}

We give the precise form of the normalization argument used below.
It also explains why the same algebraic branch works along the whole
curve.

\begin{lem}\label{normalization}
Let \(Y\) be a smooth integral closed subvariety of a smooth integral variety
\(B\) over \(k\). Let \(F_1,\ldots,F_s\) be regular formal functions
along \(Y\). If their images in \(\hO_{B,y}\) are algebraic over \(k(B)\)
at one closed point \(y\in Y\), they are induced by regular functions
on a common \'etale neighborhood of \(Y\). The converse holds at every
closed point.
\end{lem}

\begin{proof}
Let \(\eta\) be the generic point of \(Y\) and \(D=\hO_{B,\eta}\).
For each affine open \(\Spec P\subset B\) meeting \(Y\), let \(J\subset P\)
define \(Y\) there and write \(P^*=\varprojlim P/J^l\).
There are injections
\begin{equation}\label{embeddings}
           D \ \longleftarrow\ P^*\ \longrightarrow\ \hO_{B,z}
       \qquad (z\in Y\cap\Spec P\ \text{closed}).
\end{equation}
The left arrow is induced by \(P\to P_J=\OO_{B,\eta}\). On associated
graded pieces it is
\[
   J^l/J^{l+1}\ \longrightarrow\
    (J^l/J^{l+1})\otimes_{P/J} k(Y).
\]
It is injective because the immersion is regular, so these modules
are locally free over the domain \(P/J\). Here we use exactness of
Noetherian completion on finite modules \cite[Tag 00MB]{SP}.
The \(J\)-adic filtration on \(P^*\) is separated, so the left arrow
is injective. In particular \(P^*\) is a domain, since \(D\) is a
complete regular local ring.

For the other map, \(JP^*\) is in the Jacobson radical. Every maximal
ideal of \(P^*\) thus comes from a closed point \(z\) as in
\eqref{embeddings}. Its completed local ring is \(\hO_{B,z}\).
Indeed, if \(\mathfrak n\) defines \(z\) in \(P\), then \(P^*/\mathfrak n^l P^*
=P/\mathfrak n^l\) by exactness of completion and \(J^l\subset\mathfrak n^l\).
As \(P^*\) is a domain, it injects into its localization at
\(\mathfrak n P^*\), which in turn injects into its completion by
faithful flatness \cite[Tag 00MC]{SP}. This proves the other injection.
The completions at all maximal ideals are regular, so \(P^*\) is regular
and in particular integrally closed.

The images of the \(F_i\) in \(D\) agree on all these charts. On a
chart containing \(y\), clear denominators in their polynomial relations
over \(k(B)\). By \eqref{embeddings} the relations hold in \(P^*\) and
hence in \(D\). Thus
\[
             L=k(B)(F_1,\ldots,F_s)\subset\Frac D
\]
is finite over \(k(B)\). Let \(\pi\colon Z\to B\) be the normalization
in \(L\), finite because \(B\) is of finite type over a field. On every
chart, \(L\subset\Frac(P^*)\) inside \(\Frac D\). The integral closure of
\(P\) in \(L\) therefore maps into \(P^*\). These maps agree on overlaps,
as can be checked in \(D\) on smaller affine charts. They give a lift of
the formal completion to \(Z\) over \(B\). More explicitly, if \(Q\)
denotes the integral closure of \(P\) in \(L\), the maps
\[
              Q\ \longrightarrow\ P^*\ \longrightarrow\ P/J^{l+1}
\]
give compatible lifts of every thickening \(Y_l\) of \(Y\) defined by
the \((l+1)\)-st power of its ideal. Write \(j\colon Y\to Z\) for the
lift at \(l=0\). Thus the choice of point over each \(z\in Y\) is
already fixed by a single morphism.

For a closed \(z\in Y\), write \(z'=j(z)\). The composite
\(Q\to P^*\to\hO_{B,z}\) reduces modulo the maximal ideal to evaluation
at \(z'\). Localizing at \(z'\) and completing therefore gives the
second of the local maps
\[
       \hO_{B,z}\longrightarrow\hO_{Z,z'}\longrightarrow\hO_{B,z}
\]
with identity composite. The middle ring is a domain by normality and
excellence \cite[Tag 0C23]{SP}. Both complete local rings have dimension
\(\dim B\), since the points are closed and \(Z\to B\) is finite
dominant. The second map is surjective. A nonzero prime kernel would
strictly lower dimension, by adjoining the zero prime below a chain
in the quotient. Thus the two maps are inverse isomorphisms.
Hence \(\pi\) is \'etale at \(z'\) by the completed local criterion
\cite[Tag 0257]{SP}.

Finally, write \(F_i=c/d\) in \(L\) with \(c,d\in\OO_{Z,z'}\) and
\(d\ne0\). Under this isomorphism \(c\) maps to \(d\) times the given
formal germ by the construction in \(\Frac(P^*)\). Faithful flatness of completion
gives \(d\hO_{Z,z'}\cap\OO_{Z,z'}=d\OO_{Z,z'}\), so \(F_i\) is regular at
\(z'\). The \'etale and regular loci contain \(j(Y)\), since they
contain all its closed points. Shrink to their intersection and remove
the complementary part over \(Y\), which is closed there because the
section of the separated \'etale map over \(Y\) is open and closed.
All lifts of the \(Y_l\) constructed above factor through this open
neighborhood, since they have underlying image \(j(Y)\). By formal
\'etaleness they are the unique lifts extending \(j\). The induced
formal functions agree with the original \(F_i\) in each \(\hO_{B,z}\)
by the calculation with \(c/d\). The right injection in
\eqref{embeddings} on each chart proves equality along \(Y\).

Conversely a component of an \'etale neighborhood through the chosen
point is dominant and generically finite over \(B\). Its rational
functions are algebraic over \(k(B)\), and the pointed \'etale map
identifies the completed local rings.
\end{proof}

For \(Y=\{y\}\), the functions realized on pointed \'etale neighborhoods
are exactly the elements of the henselization, by its filtered colimit
description. Thus an element of \(\hO_{B,y}\) belongs to \(\OO^h_{B,y}\)
exactly when it is algebraic over \(k(B)\). No separability assumption
on a polynomial relation is needed.

\section{Two evaluations of a moving curve}

We replace \(X\) by its smooth locus. This preserves \(R\) and the
notion of algebraization. Fix \(a\), \(x\), and \(S\) as in Section~1
and choose \(b\ne a\) in \(\PP(k)\). Write \(y=f(b)\).

\begin{lem}\label{transfer}
There exist an \'etale map \(v\colon (V,o)\to(X,y)\) and a morphism
\(w\colon(V,o)\to(S,x)\) of pointed varieties such that for every
\(F\in R\),
\begin{equation}\label{transfer-eq}
       \widehat v^*(F_y)=\widehat w^*(\rho_S F)
                 \quad\text{in }\hO_{V,o},
\end{equation}
where \(F_y\) denotes the image in \(\hO_{X,y}\).
\end{lem}

\begin{proof}
Take a pointed \'etale scheme chart \(M\) of \(\Mor_k(\PP,X)\) at \(f\),
writing \(f\) also for the chosen point of \(M\). The morphism functor
is an algebraic space locally of finite presentation
\cite[Tag 0D1C]{SP}. The chart is smooth at \(f\) with tangent space
\(H^0(\PP,E)\). Indeed local lifts of a map across a small Artin
extension exist by smoothness of \(X\). Their differences form a
\v Cech cocycle in \(E\) tensored with the kernel, and
\(H^1(\PP,E)=0\). For the dual numbers the lifts are parametrized by
global sections of \(E\).

Write \(\ev_c\) for evaluation at \(c\in\PP(k)\). The differential of
\(\ev_a\) is evaluation of sections and is surjective by
\eqref{split}. Thus \(\ev_a\) is smooth at \(f\), and
\(M_S=M\times_{\ev_a,X}S\) is smooth there. The differential of
\(\ev_b\) on \(M_S\) is
\begin{equation}\label{two-points}
   \{s\in H^0(\PP,E):s(a)\in T_xS\}\longrightarrow E_b,\qquad
                                s\longmapsto s(b).
\end{equation}
Given a vector in \(E_b\), its image in the trivial quotient \(E/A\)
specifies a constant section of that quotient and thus a unique
compatible value in \(T_xS\). Lifting both prescribed values is possible
because
\[
              H^1(\PP,A(-a-b))=\bigoplus_j H^1(\PP,\OO(d_j-2))=0.
\]
Indeed we first lift the constant section using \eqref{split}, then
correct its two values by a section of \(A\). The kernel of
\eqref{two-points} is \(H^0(A(-a-b))\), of dimension
\(\sum_j(d_j-1)\), since a constant section vanishing at \(b\) is zero.
Cut \(M_S\) through
\(f\) by local functions whose differentials restrict to a basis of the
dual of the kernel. The resulting smooth \(n\)-dimensional slice \(V\)
has \(v=\ev_b|_V\) \'etale after shrinking about \(o=f\). Set
\(w=\ev_a|_V\), with values in \(S\).

Let \(D_l=\OO_{V,o}/\m_o^{l+1}\). The universal map on \(\PP_{D_l}\)
reduces to \(f\), so the pullback of \(\II\) lies in
\(\m_o\OO_{\PP_{D_l}}\). The map therefore factors through \(C_l\).
Each \(F\) pulls back to an element of
\(H^0(\PP_{D_l},\OO)=D_l\), whose values at \(a\) and \(b\) coincide.
These two values are the reductions modulo \(\m_o^{l+1}\) of the
right and left sides of \eqref{transfer-eq}, respectively. The same
\(V,v,w\) work at every order. Passing to the inverse limit gives
\eqref{transfer-eq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}]
Condition \textup{(i)} gives \textup{(ii)} on every slice by base
change to \(S\) at the chosen lift of \(x\). The point case of
Lemma~\ref{normalization} identifies \textup{(ii)} with \textup{(iii)}.
Suppose \textup{(ii)} holds. Realize the finitely many \(\rho_S F_i\)
as regular functions \(g_i\) on one pointed \'etale neighborhood
\((S',x')\to(S,x)\), taking a fiber product and shrinking if needed.
Use Lemma~\ref{transfer} and form
\[
 (V',o')=(V,o)\times_{(S,x)}(S',x'),\qquad
 v'=v\circ\operatorname{pr}_V,\quad w'=\operatorname{pr}_{S'} .
\]
The composite \(v'\colon(V',o')\to(X,y)\) is \'etale. Pulling
\eqref{transfer-eq} back to \(\hO_{V',o'}\) shows that the image of
\((F_i)_y\) is the germ of \(w'^*g_i\). Thus the entire ambient germ
is realized at \(y\), proving \textup{(iv)} by the point case of
Lemma~\ref{normalization}. This argument does not require a map of
function fields induced by \(w\). Now apply Lemma~\ref{normalization}
with \(Y=C\) to get \textup{(i)} and the assertion about every point.

If \(\rho_S F=0\), equation~\eqref{transfer-eq} gives \(F_y=0\). By
\eqref{embeddings} its image at the generic point of \(C\) vanishes,
and using the same injections on all charts gives \(F=0\).
\end{proof}

\section{Lifts, slices and finite jets}\label{shen-section}

We first describe the restriction maps at each finite order.
Write \(N^\vee=\II/\II^2\), and write \(R_q=H^0(C_q,\OO_{C_q})\).
A lift of a conormal section means a lift of its image in \(R_1\).

\begin{prop}\label{graded}
For every \(q\geq0\), restriction gives an injection
\[
                  R_q\hookrightarrow \OO_{S,x}/\m_x^{q+1}.
\]
If a basis of \(H^0(C,N^\vee)\) lifts to \(R\), all these maps are
isomorphisms and any such lifts form a system of formal coordinates.
\end{prop}

\begin{proof}
The tangent line \(T_C=\OO(2)\) maps into \(A\) since it has no
nonzero map to the trivial quotient. The conormal sequence gives
\[
             N^\vee=(A/T_C)^\vee\oplus\OO^m.
\]
Every summand of \((A/T_C)^\vee\) has negative degree, since it is a
subbundle of \(A^\vee\). Its complementary trivial part is the
annihilator of \(A\). Restriction identifies its constant sections
with \(\m_x/\m_x^2\) by transversality. Thus, for \(q\geq1\), the
natural map
\[
 H^0(C,\II^q/\II^{q+1})
   = H^0(C,\Sym^q N^\vee)
   \longrightarrow \m_x^q/\m_x^{q+1}
\]
is an isomorphism. Here we used regularity of the immersion and the
fact that every term involving a negative summand has negative degree.
These spaces are the kernels of restriction from order \(q\) to order
\(q-1\) on the two sides. Since \(R_0=k\), induction gives injectivity.

If lifts exist, their images in \(\hO_{S,x}\) have independent linear
terms and form a regular system of parameters. Polynomials in them
surject onto every truncated local ring. This gives the stated
isomorphisms, and taking limits proves the coordinate assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{coordinates}, except for the last assertion]
Proposition~\ref{graded} identifies \(R\) with \(\hO_{S,x}\), and
Theorem~\ref{criterion} identifies the indicated subrings. Choose local
parameters \(u_1,\ldots,u_m\) in the ordinary local ring \(\OO_{S,x}\).
The \(H_i=\rho_S^{-1}(u_i)\) are induced on a common \'etale
neighborhood by a map \(h\) to \(\AAff^m\). Along \(C\) their
differentials span the annihilator of \(A\) in \(E^\vee\). Thus \(h\)
is smooth along \(C\), and after shrinking it is smooth on \(U\).
The tangent bundle of the zero fiber pulls back to \(A\), which is
ample, so \(C\) is very free there.

Any prescribed formal coordinates can be written \(P(H)\) for a tuple
of power series \(P\) with zero constant term and invertible linear
part. Its truncation \(P_{\le q}\) of total degree at most \(q\)
has the same linear part. The morphism \(P_{\le q}(h)\) is defined
on the original \(U\) and agrees with the prescribed coordinates on
\(C_q\), since \(H_i\) vanish on \(C\).
\end{proof}

In these coordinates the exact test has a simple form. Since the \(u_i\)
give a pointed \'etale map \((S,x)\to(\AAff^m,0)\), they identify the
henselizations. Thus \(P(H)\) is algebraizable precisely when each
\(P_i(t)\) is algebraic over \(k(t_1,\ldots,t_m)\). This test uses
the normalized coordinates \(H\).

The lifting condition is also equivalent to the existence of a
smooth morphism on an \'etale neighborhood contracting \(C\) to a point
of a smooth \(m\)-fold. For the converse, local parameters on the base
pull back to \(m\) global conormal sections independent at every point.
They give a basis by Proposition~\ref{graded} and its proof.

\subsection*{Application to Shen's quotient sequence}
Suppose \(\operatorname{char}k=p>0\). The positive rank of \(X\) is
the maximum number of positive summands in the tangent pullback of a
free rational curve. Assume \(f\) attains this maximum \(r\). Shen
takes the quotient by the foliation given by the positive directions
of maximally free curves and repeats the construction. A step is a
splitting step when the variety is not separably rationally connected
and the positive rank stays unchanged on the quotient
\cite[Proposition~3.4]{Shen}.

Suppose every step splits. The lifting used in
Proposition~\ref{graded} is precisely the input supplied by the proof
of \cite[Theorem~4.7]{Shen}. We recall why the argument applies along
the chosen curve and which choices it permits.

First, the positive distribution is a subbundle near the whole image
of a maximally free curve. Here are details of the descent used in
\cite[Propositions~2.2 and 2.5]{Shen} that avoid assuming the individual
positive degrees are constant in a family. Take the smooth chart of
maps in Lemma~\ref{transfer} and shrink around the chosen map so that
all maps are free and maximally free. Indeed freeness is open by
vanishing of \(H^1(E(-1))\), and \(h^0(E^\vee)=m\) is minimal among
free maps, so is constant nearby by semicontinuity. For the universal
evaluation \(e\colon\PP\times M\to X\) and projection \(s\) to \(M\),
cohomology and base change shows that \(s_*e^*\Omega_X\) is locally free
of rank \(m\) and commutes with passage to fibers. The evaluation
\(s^*s_*e^*\Omega_X\to e^*\Omega_X\) is fiberwise of constant rank
\(m\). Its annihilator restricts on every curve to the positive part.

The map \(e\) is smooth onto its open image by freeness. On the fiber
product of this family with itself over that image, the two subbundles
agree at closed points by \cite[Proposition~2.2]{Shen}. The fiber product
is smooth over \(k\), so the two maps to the relative Grassmannian
agree everywhere. Faithfully flat descent thus gives a subbundle on
an open set containing \(C\). It agrees there with Shen's saturated
distribution since the two agree generically and are saturated.

Write \(X_i,C_i'\) for the successive varieties
and induced curves, starting with \(X,C\), and \(\II_i\) for the ideal
of \(C_i'\). Put
\[
   B_{i,q}=H^0(X_i,\OO_{X_i}/\II_i^{q+1}),\qquad
   L_{i,q}=\II_i^q/\II_i^{q+1}\quad(q\geq1).
\]
The curves remain embedded, and pullback from step \(i+1\) to step
\(i\) induces isomorphisms on \(H^0(L_{i+1,q})\to H^0(L_{i,q})\)
and zero maps on \(H^1(L_{i+1,q})\to H^1(L_{i,q})\)
\cite[Lemmas~4.2--4.4 and the proof of Lemma~4.6]{Shen}.
To see the mechanism, restrict the quotient differential to the
curve. Its kernel is the positive subbundle just described. In the
splitting case its image is complementary to the positive part on
the next curve pulled back by relative Frobenius
\cite[Proposition~3.1, (7)--(9) and Lemma~3.3]{Shen}. In particular
the next curve is again maximally free. Dually, the map on conormals
after Frobenius pullback has image in the trivial summand annihilating
the positive directions and identifies the two trivial summands.
On symmetric powers this gives the asserted isomorphism on sections.
The map on first cohomology factors, after Frobenius pullback, through
the first cohomology of a trivial bundle on \(\PP\), hence is zero.

Induct on \(q\) simultaneously for all \(i\). The maps
\(B_{i+1,0}\to B_{i,0}\) are isomorphisms on constants. If they are
isomorphisms at order \(q-1\), every section at that order comes from
the next step. Its obstruction to lifting to order \(q\) vanishes by
naturality of the connecting map into \(H^1(L_{i,q})\). The sequences
\[
      0\longrightarrow H^0(L_{i,q})\longrightarrow B_{i,q}
       \longrightarrow B_{i,q-1}\longrightarrow 0
\]
are therefore exact. Comparing consecutive steps gives the
isomorphisms at order \(q\). In particular every conormal section at
step zero has compatible lifts of all orders.

It follows that one may choose the lifts in Shen's construction so
that the map
\[
                   \hx\longrightarrow\Spf k[[t_1,\ldots,t_m]]
\]
is induced by a smooth map to \(\AAff^m\) on an \'etale neighborhood of
\(C\). We complete the source along \(C\) and the target at \(0\).
The resulting morphism of formal schemes need not be adic, since the
zero fiber can have dimension greater than one. For lifts already chosen,
the exact criterion is Theorem~\ref{criterion}\textup{(ii)}.

\newpage
\section{Coordinates with the same finite jet}

The obstruction to exact realization occurs even when the curve is
a fiber of a product. We use a series that works over every field.

\begin{lem}\label{gaps}
For any \(N\geq2\), the series
\(G_N(t)=\sum_{j\geq N}t^{j!}\) is transcendental over \(k(t)\).
\end{lem}

\begin{proof}
If \(Q(t,G_N)=0\) for a nonzero \(Q\in k[t,z]\), put
\(g_l=\sum_{j=N}^l t^{j!}\). Then \(Q(t,g_l)\) is divisible by
\(t^{(l+1)!}\), whereas its degree, if nonzero, is at most
\(\deg_t Q+(l!)\deg_z Q\).
For large \(l\) the bound is less than \((l+1)!\). Hence the
distinct \(g_l\) give infinitely many roots of \(Q\) over \(k(t)\),
a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{coordinates}]
Suppose \(m>0\). With \(H\) and \(P\) as in Section~\ref{shen-section}, take
\(N!>q\) with \(N\geq2\) and change the first component of
\(P_{\le q}(H)\) by adding \(G_N(H_1)\). This leaves the jet on
\(C_q\) unchanged and preserves the invertible linear part. On \(S\)
the added term becomes \(G_N(u_1)\). It remains transcendental over
\(k(u_1,\ldots,u_m)\), by comparing coefficients in the other
variables after clearing denominators. The extension
\(k(S)/k(u_1,\ldots,u_m)\) is finite because the parameters define
an \'etale map at \(x\). Hence the new first component on \(S\) is
transcendental over \(k(S)\). Theorem~\ref{criterion} excludes
algebraization.
\end{proof}

\begin{ex}[A projective splitting sequence]\label{product}
Let \(k=\overline{\mathbf F}_p\), let \(D\) be an elliptic curve over
\(k\), and take
\[
        X=\PP\times D,\qquad C=\PP\times\{d\},\qquad d\in D(k).
\]
Every rational curve projects constantly to \(D\), by L\"uroth's
theorem, including in the inseparable case. A map of degree \(e>0\)
on the first factor pulls back \(T_X\) to
\(\OO(2e)\oplus\OO\). The positive rank is one, the indicated fiber
is maximally free, and no general pair of points lies on a rational
curve. The foliation is the relative tangent bundle over \(D\).
Its quotient is relative Frobenius on the first factor times the
identity on \(D\). Indeed, on an affine line chart with coordinate \(z\),
the invariants of \(\partial/\partial z\) over a coefficient ring
\(B\) from \(D\) are \(B[z^p]\). The quotient is therefore
\((\PP)^{(1)}\times D\), with the induced curve again a fiber.
This proves splitting at every step.

For a parameter \(u\in\OO_{D,d}\) the formal function ring is
\(\hO_{D,d}=k[[u]]\), since global functions on a projective line over
an Artin ring are constants from that ring. Projection gives an
algebraization of \(u\) on an ordinary open neighborhood. The lift
\(u+G_2(u)\) has the same conormal class and defines a formal
coordinate, but fails the test on \(\{a\}\times D\).
\end{ex}

\subsection*{Use of AI}
OpenAI Codex generated the manuscript and contributed to the
mathematical argument, including the review and revision of a proof
outline from an earlier AI-assisted discussion. It also assisted with
the literature search and typesetting. No formal proof verification
is claimed.

\end{document}